\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Rational distances and primitive lattice clusters in every dimension above two},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}

\newcommand{\eps}{\varepsilon}

\newcommand{\rk}{\operatorname{rank}}

\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\one}{\mathbf 1}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=2.1em,nosep,label=\textup{(\roman*)}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Rational distances and primitive lattice clusters\\in every dimension above two\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 3.0, 3 January 2027
\end{center}

\noindent\textbf{Abstract.}
We prove Noll's infinite cluster conjecture in every dimension $d\ge3$. For every $n\ge3$ there are infinitely many non-similar configurations of $n$ points in $\Z^d$ in general position with integral distances of greatest common divisor one. The least diameter $D_d(n)$ satisfies
$\log D_d(n)\ll_d(\log n\log\log n)^2$. Except in dimensions three and six we replace the square by the first power. The sharper estimate uses a common scale for exponentially many points on curves with only two complex poles. In dimension ten we prescribe the squared norm and construct two rank-five forms. We also prove conditional lower bounds. Under weak Bombieri--Lang and a rank bound for elliptic curves, every noncollinear integer distance set in $\R^d$ has log diameter at least of order $\log n\log\log n$. Under a truncated Vojta inequality we characterize the dimensions attaining this order by a two-pole condition. In dimension three we obtain a strictly larger order subject to a recent classification of space curves. All constructions and upper bounds are unconditional.

\section{Rational distances and the cluster conjectures}

Noll asks whether there are infinitely many primitive $n_d$-clusters for every $n>2$ and $d>1$ \cite{Noll}. The first cases singled out on his list in dimensions three, four and five have eight, nine and ten points respectively. For example, in dimension four one must find nine integer vectors with 36 integral distances of greatest common divisor one. Every five vectors must be affinely independent, and each sphere must miss at least four of the nine points.

We use the following conventions throughout. A set in $\R^d$ is in \emph{general position} if every subset of size at most $d+1$ is affinely independent and no $d+2$ points lie on a sphere. This also excludes $k+3$ points on a $k$-sphere for $1\le k<d-1$, by the affine condition. An $n_d$-cluster consists of $n$ points of $\Z^d$ in general position with all distances integral. It is \emph{primitive} if those distances have greatest common divisor one. We count up to Euclidean congruence. This agrees with choosing one canonical representative for each of Noll's prime clusters \cite{Noll,KNRS}.

\begin{theorem}\label{th:main}
For all $d\ge3$ and $n\ge3$ there are infinitely many pairwise non-similar primitive $n_d$-clusters. They can be chosen to have distinct pairwise distances. When $n\ge d+1$ they can simultaneously have the order type of $n$ ordered points on the moment curve in $\R^d$.
\end{theorem}

Thus the infinite alternative of the Erd\H{o}s--Noll infinite-or-bust conjecture holds throughout this range \cite[Conjecture~1]{KK}, \cite[p.~2 of the preprint]{KNRS}. We make no assertion for the planar cluster conjectures.

For a nonempty finite collection of positive rational numbers we write $\gcd_{\Q}$ for the positive generator of the additive subgroup of $\Q$ that they generate. For a finite set $Y$ with at least two points and rational distances put
\[
 g(Y)=\gcd_{\Q}\{\norm{x-y}:x,y\in Y,\ x\ne y\}.
\]
The primitive scale is fixed by the metric. Once the distances have been divided by $g(Y)$, there is no further freedom to dilate the configuration.

\begin{theorem}\label{th:infinite}
For each $d\ge3$ there is a countably infinite $X\subset\Q^d$ in general position whose distances between distinct points are rational and pairwise distinct. For every finite $Y\subset X$ with $|Y|\ge2$, the set $g(Y)^{-1}Y$ admits a congruent realization in $\Z^d$. The set $X$ may be taken dense on an open arc of a rationally parametrized curve. In parameter order, all determinants on $d+1$ rows of $(1,x)$ have the same nonzero sign, and likewise for all determinants on $d+2$ rows of $(1,x,\norm{x}^2)$.
\end{theorem}

For $n\ge3$ let $D_d(n)$ be the minimum diameter of a primitive $n_d$-cluster.

Write $L(n)=\log n\log\log n$ for $n\ge3$. All implied constants may depend on the dimension. The next theorem quantifies the cost of imposing both the lattice and the general-position conditions.

\begin{theorem}\label{th:diam}
For every fixed $d\ge3$,
\[
 \log D_d(n)\ll_d L(n)^2,\qquad
 \log D_d(n)\ll_d L(n)\quad\text{if }d\notin\{3,6\}.
\]
Both bounds hold with the distinct-distance and order-type conditions of Theorem~\ref{th:main}.
\end{theorem}

For comparison, Greenfeld, Iliopoulou and Peluse proved an unconditional lower bound of order $L(n)$ for the log diameter of a noncollinear planar integer distance set \cite[Corollary~1.7]{GIP}. Here is a higher-dimensional bound with arithmetic hypotheses. We give its proof separately in Section~\ref{sec:lower}.

\begin{theorem}\label{th:lower}
Assume weak Bombieri--Lang over number fields and
\[
  \rk E(\Q)\ll \frac{\log(3N_E)}{\log\log(9N_E)}
\]
for elliptic curves over $\Q$ of conductor $N_E$. If $n$ points in $\R^d$ are noncollinear and all their pairwise distances are integers, their diameter $M$ satisfies $\log M\gg_d L(n)$ as $n\to\infty$. Consequently
\[
       \log D_d(n)\asymp_d L(n)\qquad(d\ge3,\ d\notin\{3,6\}).
\]
\end{theorem}

The proof counts integral points on curves of bounded degree. A subsequent argument in \cite[Theorem~7.1]{Curves} gives the same lower bound assuming weak Bombieri--Lang alone. We retain the proof here with its explicit rank hypothesis. The decisive distinction for the upper bound is visible on the parameter line. We call a rational parametrization \emph{two-pole} if its coordinates have poles only at one nonreal conjugate pair on the complex projective line. We require the distance identity and linear independence in Definition~\ref{def:dist}.

\begin{theorem}\label{th:alternative}
Assume the truncated Vojta inequality stated in \cite[Theorem~A]{VO}. For every $d\ge3$ exactly one of the following holds.
\begin{enumerate}
\item There is a two-pole distance parametrization in dimension $d$. Then $\log D_d(n)\asymp_d L(n)$.
\item No such parametrization exists. Then $\log D_d(n)/L(n)\longrightarrow\infty$.
\end{enumerate}
With the additional classification in \cite[Theorem~1]{Space}, the second alternative holds for $d=3$.
\end{theorem}

Section~\ref{sec:alternative} gives the proof and the exact hypotheses from recent preprints. Dimension six remains open in this criterion. In dimension ten the construction in Section~\ref{sec:ten} removes the real pole present in the previous version.

\subsection{Previous results and the three obstructions}

Anning and Erd\H{o}s \cite{AE} proved that any infinite set in a finite-dimensional Euclidean space with integral distances is collinear. In Theorem~\ref{th:infinite} the scale depends on the finite subset. Kohnert and Kurz \cite[p.~2107]{KK} noted the absence at the time of even a single example with $n\ge d+5$ in affine general position in dimensions $d\ge3$. The lattice problem also requires the sphere condition.

Qiu \cite[Theorems~1.2, 1.3, 1.6 and 1.7]{Qiu} constructed infinite rational distance sets in affine general position in every dimension, in general position in odd dimensions, and with rational coordinates in affine general position in even dimensions and in general position for $d\equiv1\pmod4$. He also realized the cyclic order types with integral distances and proved the primitive cluster result in dimension three, using the integral realization theorem of Marshall and Perlis \cite{MP}. We use Qiu's idea of squaring a sum of half-integral harmonics and his use of rational quadratic forms. The three restrictions discussed in \cite[\S6.2]{Qiu} require different arguments.

First, on the harmonic curve each frequency supplies two coordinates. Projection from a point of the sphere gives odd target dimension. Retaining both coordinates in every pair in even dimension leaves all the points on one sphere. We introduce a term depending on the \emph{sum} of the two angles in the square root of the distance kernel. It separates the two middle coordinates. One can now be removed while the other stays positive.

Second, the rational Gram matrix can have square determinant without admitting Euclidean coordinates of its own rank over $\Q$ \cite[Proposition~6.2]{Qiu}. Even if the rational form is standard, projective changes of coordinates can introduce extra poles. A single real pole matters here. Clearing its denominator separately at each point can cost much more than clearing a whole pair of complex poles at once. We keep the coordinates trigonometric polynomials. In the most difficult residue class $3\bmod 4$, two frequencies separate five directions from the remaining pairs. This frees the norm form used to satisfy the local quadratic constraints.

Third, clearing denominators can destroy primitivity. We prove that closeness of the signed unit secants to a single direction over $\Q_2$ suffices for realization at the primitive scale. The proof works for arbitrary rational configurations satisfying that local condition. It uses representation of large powers of four and a four-coordinate operation over $\Z[1/2]$.

To see why the number of poles enters the answer, consider parameters $t=a/b$ at which the coordinate denominators divide powers of $a^2+Db^2$. Products of split prime ideals supply many such pairs with all norms dividing the same integer. A pole at infinity introduces an extra factor $b$. In that case we start with more primes and select many products with exactly the same imaginary coefficient. This common-denominator argument is given in Section~\ref{sec:arc}. It replaces the separate smooth-value estimate in the first version.

The dimension threshold has a counterpart in the plane. Assuming the strong Bombieri--Lang input cited there, Desai \cite[Corollary~1.3]{Desai} shows that an infinite planar rational distance set lies on a line with at most four exceptions or on a circle with at most three exceptions. The positive constructions here are independent of this input. Theorem~\ref{th:infinite} concerns general position on an algebraic curve.

\section{The first three dimensions and explicit clusters}\label{sec:small}

Here are three curves with a common denominator. Let $x=t^2$ and define
\begin{align*}
 U_3(t)&=\big(t(x^2-6x-7),\,8t(x-3),\,8x(x+5)\big),\\
 U_4(t)&=\big(t(x+1)^2,\,4t(x+1),\,8t,\,4x(x+3)\big),\\
 U_5(t)&=\big(t(x^2-2x-3),\,4t(x+1),\,4t(x-3),\,4x(x+5),\,4x(x+1)\big).
\end{align*}
Put $X_d(t)=U_d(t)/(1+t^2)^2$. For $d=3,4,5$ take $(A_d,B_d)=(25,8),(9,0),(13,4)$ respectively. Then
\begin{equation}\label{eq:low}
 \norm{X_d(t)-X_d(s)}^2
 =\left(\frac{(t-s)(A_d+t^2+s^2+B_dts+t^2s^2)}
 {(1+t^2)(1+s^2)}\right)^2 .
\end{equation}
Indeed, $\norm{U_d(t)}^2=t^2(A_d+t^2)^2(1+t^2)^2$. Polarizing the displayed identity for distances amounts to the polynomial equality
\begin{align*}
 2 U_d(t)\cdot U_d(s)
 &=t^2(A_d+t^2)^2(1+s^2)^2+s^2(A_d+s^2)^2(1+t^2)^2\\
 &\quad -(t-s)^2(A_d+t^2+s^2+B_dts+t^2s^2)^2 ,
\end{align*}
which follows by multiplication. The polynomial coordinates of $U_d$ are independent, by separating the odd and even powers. The polynomials $(1+t^2)^2$ and $t^2(A_d+t^2)^2$ add a constant term and a term of degree six respectively. Hence
\begin{equation}\label{eq:ind}
       1,\quad X_{d,1},\ldots,X_{d,d},\quad \norm{X_d}^2
\end{equation}
are linearly independent over $\R$. In particular no sphere contains the curve. In dimension four, the equation of any sphere pulls back to a nonzero polynomial of degree at most six. The short-arc step in Lemma~\ref{lem:arc} reduces the allowed number of intersections from six to five. The three-dimensional example also lies in the degree-five range illustrated by \cite[(47)]{Qiu}.

\subsection{Integer coordinates for the three tests of Noll}

Each list below starts with the origin, denoted by $0$. The diameters are $675$, $972$, and $1160$, respectively. No minimality is claimed.
\[
\begin{aligned}
 8_3:\quad &0,\ (0,-400,300),\ (24,-232,90),\ (24,-168,210),\\
           &(96,-272,180),\ (96,-128,120),\ (600,-200,150),\ (264,152,15).
\end{aligned}
\]
\[
\begin{aligned}
 9_4:\quad &0,\ (0,-480,768,-150),\ (-360,0,288,225),\\
           &(-360,-480,480,-375),\ (144,-60,60,-25),\ (144,-420,708,-125),\\
           &(-336,-60,348,375),\ (-336,-420,420,-525),\ (-288,60,84,75).
\end{aligned}
\]
\[
\begin{aligned}
 10_5:\quad &0,\ (600,300,-600,0,0),\ (348,210,-60,-36,-180),\\
            &(252,90,-540,-36,-180),\ (-168,20,-120,-624,240),\\
            &(768,280,-480,-624,240),\ (408,420,-120,-144,-240),\\
            &(192,-120,-480,-144,-240),\ (300,150,-300,-900,300),\\
            &(-228,-15,-60,-396,180).
\end{aligned}
\]
In the same order, the parameters in \eqref{eq:low} and the multipliers on the distances are
\begin{align*}
 &(1,-1,2,-2,3,-3,0,1/2), &&50,\\
 &(1/2,-1/2,2,-2,1/3,-1/3,3,-3,1), &&150,\\
 &(1,-1,2,-2,1/3,-1/3,3,-3,0,1/2), &&150.
\end{align*}
The accompanying program checks the distances, the gcd and every determinant of the two indicated sizes directly on the integer vectors. The examples in this section need not have distinct distances.

\section{Integral realization at the primitive scale}\label{sec:dyadic}

We take the usual dot product as the integral bilinear form. Write $I_d$ for the quadratic form $\sum_{i=1}^d x_i^2$ and $e_1=(1,0,\ldots,0)$.

\begin{theorem}\label{th:local}
For each $d$ there is an integer $K_d\ge0$ with the following property. Suppose a finite $P\subset\Q^d$ contains $0$, has integral distances and satisfies
\[
                 P\ \subset\ \Z_2 e_1 +2^{K_d}\Z_2^d .
\]
Some rational orthogonal transformation carries $P$ into $\Z^d$.
\end{theorem}

The condition at 2 matters. For instance, the points $0,e_1,(1,1,1,1)/2$ of $\Q^4$ form a unit equilateral triangle. Two of its edges have inner product $1/2$ at the origin, precluding an integral realization.

\begin{lemma}\label{lem:inflate}
If $P$ has integral distances, contains $0$ and lies in $\Q^d\cap\Z_2^d$, then $P$ lies in a positive definite integral unimodular lattice $M\subset\Q^d$ with $M\otimes\Z_2=\Z_2^d$.
\end{lemma}

\begin{proof}
At an odd prime $p$ all the inner products of elements of $P$ are integral by polarization. Adjoin a sufficiently high power of $p$ times the standard lattice to their $\Z_p$-span and extend to a maximal integral lattice. The extension terminates since every proper enlargement decreases the valuation of the Gram determinant.

In an orthogonal basis over $\Z_p$ every diagonal entry is a unit or $p$ times a unit, by maximality. The unit parts of the latter entries define an anisotropic form modulo $p$. Otherwise a lift of a nonzero isotropic vector in those coordinates could be divided by $p$ and adjoined integrally. Thus there are at most two such entries. Their number is even since the determinant is a square in $\Q_p$. If they are $pu,pv$, anisotropy gives $\left(\frac{-uv}{p}\right)=-1$. This is the Hilbert symbol $(pu,pv)_p$. The unit entries have trivial mutual symbols, and their cross terms with the two entries cancel. We would obtain Hasse invariant $-1$ in $I_d$, a contradiction. The extension is therefore unimodular.

Use $\Z_2^d$ at 2 and the standard lattice at every prime where $P$ is already integral. Intersect the local lattices inside $\Q^d$. The intersection has the prescribed completions by the Chinese remainder theorem. Its integral Gram determinant is positive and a unit everywhere.
\end{proof}

\begin{lemma}\label{lem:den}
There is an integer $k=k(d)\ge0$ such that for any $M$ as in Lemma~\ref{lem:inflate} there is a rational isometry $g$ with $gM\subset 2^{-k}\Z^d$.
\end{lemma}

\begin{proof}
First invert 2. We show by induction that $M[1/2]$ has an orthonormal basis over $\Z[1/2]$. For $d\le4$ the open ball of radius $\sqrt2$ has volume greater than $2^d$. Minkowski's convex body theorem gives a vector of squared norm one, so that one may split it off over $\Z$ and repeat.

Suppose $d\ge5$. For every $j\ge0$ the integer $4^j$ is represented locally everywhere by $M$. At 2 this follows from the specified completion. At odd primes a unimodular lattice of rank $d$ and square determinant is isometric to the standard one by the finite-field classification and lifting. By Tartakowsky's theorem \cite{Tar,BD} the lattice $M$ represents $4^j$ for all sufficiently large $j$. Division of such a vector by $2^j$ gives a vector $v$ of squared norm one in $M[1/2]$.

Split off $v$ over $\Z[1/2]$ by orthogonal projection. Identify $v^\perp$ over $\Q$ with $I_{d-1}$ by a rational orthogonal change of coordinates. The complement is unimodular at every odd prime. Give it the standard completion at 2 and intersect as in Lemma~\ref{lem:inflate}. This gives a lattice to which induction applies, and inverting 2 restores the original complement.

Clearing powers of two now gives the assertion for each $M$. To see uniformity, there are only finitely many isometry classes of positive definite integral unimodular lattices in fixed rank. Indeed, Minkowski's second theorem bounds the product of the successive minima, each at least one. A set of independent vectors of bounded length therefore spans a sublattice of bounded index with one of finitely many integral Gram matrices. Each has only finitely many integral overlattices, all contained in its dual. Isometries between full lattices extend rationally. We may take the maximum exponent over representatives.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:local}]
Take $K_d=2k(d)$. Choose $M,g$ by the two lemmas and write $w=ge_1$. Then $w\in 2^{-k}\Z_2^d$ has squared norm one, since $e_1\in M\otimes\Z_2$. We reduce its denominator over $\Q_2$ by the signed Hadamard operation used for dyadic unit vectors in \cite[Lemmas~1--3]{AGLR}.

If $a=2^j w\in\Z_2^d$ with $j>0$, then $\sum a_i^2=4^j$. Reduction modulo four shows that the number of odd entries is divisible by four. Group these entries into fours and change their signs to make them $1\bmod 4$. On each group apply
\[
 \frac12\begin{pmatrix}
 1&1&1&1\\
 1&-1&1&-1\\
 1&1&-1&-1\\
 1&-1&-1&1
 \end{pmatrix}.
\]
Every resulting entry is even. The other entries already were even. Repeating for $j=k,k-1,\ldots,1$ gives an orthogonal $U$ with entries in $2^{-k}\Z$ such that $Uw\in\Z_2^d$.

Now $UgP$ is integral at all odd primes. At 2 we have
\[
 UgP\subseteq\Z_2 Uw+2^{2k}Ug\Z_2^d\subseteq\Z_2^d,
\]
because $g\Z_2^d\subseteq2^{-k}\Z_2^d$. This proves the assertion.
\end{proof}

\section{From rational curves to primitive configurations}\label{sec:arc}

\begin{definition}\label{def:dist}
Call $X\in\Q(t)^d$ a distance parametrization if its lifted coordinates \eqref{eq:ind} are linearly independent and
\begin{equation}\label{eq:defdist}
       \norm{X(t)-X(s)}^2=f(t,s)^2,\qquad f\in\Q(t,s).
\end{equation}
\end{definition}

\begin{lemma}\label{lem:arc}
A distance parametrization in dimension $d$ gives the conclusions of Theorems~\ref{th:main} and \ref{th:infinite} in that dimension.
\end{lemma}

\begin{proof}
First choose an open bounded interval $I$ where all the evaluation determinants of sizes $d+1,d+2$ have fixed nonzero signs on increasing tuples. To justify this choice, take the functions in \eqref{eq:ind} in the indicated order. Each initial Wronskian is a nonzero rational function. Indeed, row reduction of the Taylor series at an ordinary point gives a basis with distinct initial exponents, whose leading Wronskian coefficient is a nonzero Vandermonde factor times the leading coefficients. Remove poles and the finitely many zeros of these Wronskians. On any remaining interval a nonzero linear combination of the first $r$ functions has at most $r-1$ distinct zeros. To see this, divide by the first function $u_1$ and differentiate. The Wronskian of the first $j$ functions $(u_i/u_1)'$, $i=2,\ldots,r$, is $W(u_1,\ldots,u_{j+1})/u_1^{j+1}$, by the product rule. The claim follows by induction and Rolle's theorem. Connectedness gives the signs. The first determinant gives affine general position, and a sphere through $d+2$ points would make the second determinant vanish.

Next write $f(t,s)=(t-s)R(t,s)$. The diagonal is a simple zero of $f$ since the diagonal value of the squared divided difference is $\norm{X'(s)}^2\ne0$ as a rational function. Choose a rational $t_0$ at which $R$ is regular and nonzero at $(t_0,t_0)$ and $X$ is regular. After a rational reflection we may suppose that $X'(t_0)/R(t_0,t_0)=e_1$. For $s,t$ in a sufficiently small open ball $B\subset\Q_2$ about $t_0$, the signed unit secant satisfies
\begin{equation}\label{eq:near}
 \frac{X(t)-X(s)}{(t-s)R(t,s)}\ \in\ e_1+2^{K_d}\Z_2^d.
\end{equation}
This follows from continuity of the divided difference, including on the diagonal. In particular every finite selection of distinct rational parameters in $I\cap B$ works at its primitive scale. Translate one point to the origin and divide by the rational gcd. Each vector is then an integer times a signed unit secant. Theorem~\ref{th:local} applies.

The rational parameters in $I$ that also belong to $B$ are dense in $I$ by weak approximation. To make all distances distinct, choose the parameters successively, visiting a countable basis of intervals in $I$. For each previous point, a prescribed distance cuts out a sphere, and equality of distances to two previous points cuts out a hyperplane. Thus a finite set of parameters is excluded at each step. The resulting set proves Theorem~\ref{th:infinite}. Fixing $n-1\ge2$ points and varying the last produces infinitely many similarity types. In a single similarity type the distance between two fixed points permits only finitely many scales, and at each scale all distances belong to a fixed finite set. Distinctness of distances then leaves only finitely many choices. The constant signs give the asserted order type, up to reversal of orientation.
\end{proof}

\subsection{One scale for many parameters}

\begin{proposition}\label{prop:norm}
Suppose a distance parametrization has the form
\[
               X(t)=\frac{P(t)}{(t^2+D)^e},\qquad
            P\in\Q[t]^d,\quad D,e\in\Z_{>0}.
\]
Then $\log D_d(n)\ll_X L(n)^2$. If $\deg P\le2e$, then
$\log D_d(n)\ll_X L(n)$. Both assertions include the extra conditions in Theorem~\ref{th:diam}.
\end{proposition}

\begin{proof}
Fix a bounded interval $I$ with compact closure and a dyadic ball $B$ as in Lemma~\ref{lem:arc}. We may shrink them. It suffices to supply $C_X n^3$ distinct slopes $a/b$ in $I\cap B$ and a single positive integer $H$ clearing the coordinates at all those slopes. Indeed, at the $j$th step the old distances exclude $O_X(j^3)$ points by the sphere condition and the perpendicular bisectors exclude $O_X(j^2)$ more. Once the coordinates are integral the rational distances are integers, as their squares are integers. The diameter is $O_X(H)$ by boundedness, and the subsequent passage to the primitive scale can only decrease it.

Put $K=\Q(\sqrt{-D})$. The prime number theorem in arithmetic progressions supplies $\gg_D x/\log x$ primes $p\le x$ with $p\equiv1\bmod 4D$. These split in $K$. Choose one prime ideal above each of them, then keep a most frequent ideal class. This leaves $s\ge c_D x/\log x$ primes. Let $k$ be a multiple of the class number. For every $k$-element subset $J$ of these primes, the ideal product is principal. Take a generator $\alpha_J$. Then
\[
        2\alpha_J=A_J+B_J\sqrt{-D},\qquad
        A_J^2+D B_J^2=4\prod_{p\in J}p .
\]
Here one should take $D$ squarefree, as we may by a rational dilation of $t$. Thus $A_J,B_J$ are integers. No two generators are rational multiples, since the ratio of their norms would be a rational square.

We can move a fixed positive proportion of these generators into both prescribed open sets by one multiplier, chosen from a fixed finite list in $\Z[\sqrt{-D}]$. Indeed the real projective directions form a compact circle. At 2 the pairs $(A_J,B_J)$ lie in the compact set of pairs in $\Z_2^2$ whose norm has valuation two. All these elements are invertible in $K\otimes\Q_2$, even in the split case. At any pair of local directions one can multiply separately at the two places to reach directions in $I$ and $B$ of nonzero norm. Approximate the two multipliers simultaneously by one element of $K$, and clear its denominators. This still works in a neighborhood of the original pair. A finite cover gives the assertion.

Write $a+b\sqrt{-D}$ for the products after this multiplication. Their norms divide
\[
             H_0=c\prod_{p\in\mathcal P}p,\qquad \log H_0\ll_X x,
\]
where $\mathcal P$ is the set of the $s$ retained primes and $c$ depends only on the finite list. Also $|b|\ll_X x^{k/2}$, and $b\ne0$. If $\deg P\le2e$, a fixed integer times $H_0^e$ clears all coordinates. Take $x=Ck\log k$ with $C$ large enough that $s\ge2k$. The number of slopes is $\gg_X\binom{s}{k}\ge c_X2^k$.

For arbitrary degree, keep a most frequent value of $b$. The number of slopes left is at least
\[
       c_X\binom{s}{k}x^{-k/2}
       \ \ge\ c_X\left(\frac{c_D\sqrt{x}}{k\log x}\right)^k .
\]
Taking $x=C k^2(\log k)^2$ with $C$ sufficiently large makes the base at least two. A fixed integer times $H_0^e |b|^{\max(0,\deg P-2e)}$ clears all coordinates. Its logarithm is $O_X(x)$ in this case as well. In both arguments choose $k$ of order $\log n$ with a sufficiently large constant, rounded up to a multiple of the class number.
\end{proof}

A rational change of the parameter by translation and dilation puts any nonreal conjugate pair of quadratic poles into the form $t^2+D=0$ with $D$ a positive squarefree integer. Regularity at the real point at infinity gives $\deg P\le 2e$. This proves the upper bound in the first alternative of Theorem~\ref{th:alternative} without any arithmetic hypothesis.

\section{Euclidean coordinates from distance kernels}\label{sec:kernel}

We will construct parametrizations by using both variables of the squared distance. For a vector $v(t)$ of rational functions such that $1$ and its entries are linearly independent, suppose that an antisymmetric rational function $F$ gives
\begin{equation}\label{eq:gram}
   -\tfrac12 F(t,s)^2=c+w^Tv(t)+w^Tv(s)+v(t)^TMv(s),
   \qquad M=M^T .
\end{equation}
Suppose $M$ is positive semidefinite of rank $d$ and its quotient by the radical is isometric over $\Q$ to the standard form $I_d$. Thus $M=B^TB$ with $B$ rational of full row rank. Setting $s=t$ first and subtracting the two diagonal identities gives
\[
       X=Bv,\qquad \norm{X(t)-X(s)}^2=F(t,s)^2,\qquad
       \norm{X(t)}^2=-c-2w^Tv(t).
\]
Consequently \eqref{eq:ind} holds precisely when $w\notin\operatorname{im} M$. In particular a zero row with nonzero corresponding entry of $w$ does the job. This criterion preserves any restriction on the poles of $v$. We use $\ang{a_1,\ldots,a_r}$ for a diagonal form and $\simeq$ for rational isometry. Determinants of quadratic forms are taken modulo nonzero rational squares. For singular forms we take the quotient first.

\subsection{A local choice of the norm conic}

Put $N_D=\ang{1,D}$ for $D>0$. For a nondegenerate rational form $R$ of rank $r$ and determinant $A$, the determinant of $N_D\otimes R$ is $D^r$. Its Hasse invariant at a place $v$ is
\begin{equation}\label{eq:hasse}
             (A,-D)_v\,(D,-1)_v^{\binom r2}.
\end{equation}
Indeed each diagonal entry $a$ of $R$ contributes $\ang{a,Da}$ with symbol $(a,-D)_v$, and each pair of such blocks contributes $(D,D)_v=(D,-1)_v$. We use the Hilbert symbol with values in $\{1,-1\}$ and the Hasse invariant given by the product over unordered pairs. We use the local classification, reciprocity and Hasse--Minkowski in their usual forms \cite[Chapters~III--IV]{Serre}.

\begin{lemma}\label{lem:choose}
Let $J,A$ be positive rationals and $s$ a nonnegative integer. If $s$ is odd, suppose that the square class of $-A$ over $\Q_2$ is different from both $1$ and $J$. There is a positive integer $D$ with
\begin{equation}\label{eq:symbols}
      (J,-D)_v=1,\qquad (A,-D)_v(D,-1)_v^s=1
               \qquad\text{for every place }v.
\end{equation}
In particular $J$ and $JD$ are represented by $N_D$ over $\Q$.
\end{lemma}

\begin{proof}
With $z=-D$, the second equation is
\[
          ((-1)^s A,z)_v=(-1,-1)_v^s .
\]
The real conditions are automatic. At 2 take $z$ square if $s$ is even. Otherwise, by nondegeneracy of the Hilbert pairing on local square classes one can annihilate the span of $J$ and take value $-1$ on $-A$. At each odd prime dividing a numerator or denominator of $J$ or $A$, prescribe $z$ to be a square. These prescriptions work because $(-1,-1)_p=1$ at all odd primes.

Take $D=2^e\ell$ with $e\in\{0,1\}$ dictated by the valuation at 2. Choose the odd prime $\ell$ outside the prescribed primes. Its residue modulo eight and one nonzero residue at each prescribed odd prime can be specified simultaneously by the Chinese remainder theorem and Dirichlet's theorem. At every other odd prime except $\ell$ all symbols are of units. Reciprocity gives both equations at $\ell$. Finally the first condition is the local norm criterion for $x^2+Dy^2=J$. Apply Hasse--Minkowski to $\ang{1,D,-J}$. Since $D$ is itself a norm, so is $JD$.
\end{proof}

\section{Separating the middle frequencies}\label{sec:deform}

Let $\delta=\theta-\phi$ and $U=\theta+\phi$. We parametrize the angles by
\[
    e^{i\theta/2}=\frac{t+i\sqrt D}{t-i\sqrt D},\qquad
    e^{i\phi/2}=\frac{s+i\sqrt D}{s-i\sqrt D}.
\]
Here $D$ is a positive integer. Each $\cos(k\theta)$ and $\sin(k\theta)/\sqrt D$ for integral $k$ is rational in $t$ over $\Q$ and regular away from $t^2+D=0$, including at infinity. The same holds for rational phase shifts in the following sense. Take $Z=x^2+Dy^2>0$ with $x,y\in\Q$ and set $e^{i\lambda/2}=(x+i\sqrt D\,y)/\sqrt Z$.

Fix $m\ge3$ and rational numbers $b_0,\ldots,b_m,\tau$, with $b_0>0$ and
\[
        b_{m-1}b_m=\tau^2\ne0,\qquad b_{m-1}\ne b_m .
\]
Extend $b_j$ by zero and put
\begin{align}
 P&=\sum_{j=0}^m b_j\sin((j+\tfrac12)\delta)
             +2\tau\sin(\delta/2)\cos(mU+\lambda),\label{eq:P}\\
 L_k&=\sum_{i+j=k-1} b_i b_j-2\sum_i b_i b_{i+k}
                                  +2\tau^2\one_{k=1},\label{eq:L}\\
 g&=L_m-4\tau b_0,\qquad h=L_m+4\tau b_0 .\notag
\end{align}
The signed distance will be $F=2P/\sqrt D$. For $1\le k<m$ take
\[
 R_k=\begin{pmatrix}L_k&2\tau(b_{m-k-1}-b_{m-k})\\
              2\tau(b_{m-k-1}-b_{m-k})&L_{2m-k}\end{pmatrix}.
\]
Enlarge $R_1$ by a third row and column with last column
$(2\tau b_m,\tau^2,b_m^2)^T$. Let $R$ be the orthogonal sum of these blocks.

\begin{proposition}\label{prop:block}
The mixed form in \eqref{eq:gram} for $F$ is
\begin{equation}\label{eq:block}
     (N_D\otimes R)\ \perp\ \ang{DgZ,hZ,1},
\end{equation}
modulo its radical. The vector of one-variable coefficients lies outside its image in the original coordinates. Hence if \eqref{eq:block} is isometric to $I_d$, we get a two-pole distance parametrization in dimension $d$.
\end{proposition}

\begin{proof}
Writing $C=\sum b_i^2+2\tau^2$ and using the product-to-sum formulas gives
\begin{align*}
 -2P^2={}&-C+\sum_{k=1}^{2m+1}L_k\cos(k\delta)\\
 &-4\tau\sum_{j=0}^{m+1}(b_j-b_{j-1})\cos(j\delta)\cos(mU+\lambda)\\
 &-2\tau^2(1-\cos\delta)\cos(2mU+2\lambda).
\end{align*}
Use phase shifts $\psi_k=0$ below $m$, $\psi_m=\lambda/2$ and $\psi_k=\lambda$ above $m$. Our coordinate functions are
\[
       \cos(k\theta+\psi_k),\qquad
       \frac{\sin(k\theta+\psi_k)}{\sqrt D}
               \qquad (1\le k\le2m+1)
\]
with both functions at $m$ multiplied by $\sqrt Z$. They are rational over $\Q$ and independent together with $1$ by uniqueness of Fourier coefficients. The same parametrization makes $P/\sqrt D$ rational.

The $j=0$ term splits the coefficients at $m$ into $g,h$. After division by $D$ and the coordinate changes these give $g/(DZ),h/Z$. The $j=m$ term couples the constant to the cosine at $2m$ with nonzero coefficient $2\tau(b_{m-1}-b_m)$. The two diagonal entries at $2m$ before division are $2b_{m-1}b_m\mp 2\tau^2$, namely $0$ and $4\tau^2$. No other mixed term couples to this frequency.

For $1\le j<m$ the mixed terms couple $k=m-j$ to $2m-k$ with opposite signs on the cosine and sine pairs. Reverse the sine signs at $m<k<2m$. The $j=m+1$ term couples $1$ and $2m+1$ with the same sign in both pairs. The product $\cos\delta\cos(2mU+2\lambda)$ couples $2m-1$ to $2m+1$ with equal signs after the reversal. These blocks give $R/D$ and $R$, proving \eqref{eq:block}.
\end{proof}

\subsection{Three dimensions from one deformation}

Normalize $b_0=1$. Put
\begin{equation}\label{eq:B}
 \Lambda=\frac12\sum_{i=1}^{m-2}b_i b_{m-1-i},\qquad
 B=\frac{\Lambda}{1+2\eta-\eta^2},\qquad
 b_m=B,\quad b_{m-1}=\eta^2 B,\quad \tau=\eta B .
\end{equation}
These formulas force $g=0$ and $h=8\eta B$. Let $r$ and $A$ be the rank and quotient determinant of $R$.

\begin{proposition}\label{prop:targets}
Assume $\eta>0$, $\eta\ne 1$, $B>0$, $R$ positive semidefinite, and take one of the two rows below.
\[
\begin{array}{c|c|c}
 d&r&s\\ \hline
 4m&2m-1&m\\
 4m-2&2m-2&m-1
\end{array}
\]
If $s$ is odd, assume that $-A$ lies outside the square classes $1,h$ in $\Q_2$. There is a two-pole distance parametrization in dimension $d$. The first row also gives one in dimension $4m+1$.
\end{proposition}

\begin{proof}
Choose $D$ by Lemma~\ref{lem:choose} with $J=h$. For even $r$ take $Z=h$ so that $\ang{hZ,1}\simeq I_2$. For odd $r$ take $Z=hD$ so that $\ang{hZ,1}\simeq N_D$. Set aside the $I_2$ summand when $r$ is even. In either case the $2s$ norm pairs have product of scale factors $A$ modulo squares. The determinant is a square and the Hasse invariant is one by \eqref{eq:hasse} and \eqref{eq:symbols}. This proves the even cases.

For $4m+1$, replace $2\eta$ in the denominator of $B$ by $(u+u^{-1})\eta$ for a rational $u>1$ near one. Now
\[
  L_m=2\tau(u+u^{-1}),\qquad
  \frac gh=\left(\frac{u-1}{u+1}\right)^2,\qquad g,h>0 .
\]
The full matrix $R$ stays positive definite. When $m$ is odd, choose $u$ also sufficiently close to one at 2 so that the square classes of $A,h$ persist. In particular $-Ah$ is nonsquare there. With $Z=1$ the form is
$N_D\otimes(R\perp\ang{h})\perp\ang{1}$. Apply Lemma~\ref{lem:choose} with $J=1$, determinant $Ah$ and $s=m$ to conclude.
\end{proof}

\section{Real and dyadic parameters}\label{sec:param}

We construct the first row of Proposition~\ref{prop:targets} for $m\ge3$ and the second for $m\ge6$. Write $R^*=R$ in the first row. In the second row we delete one zero coordinate and call the resulting matrix $R^*$. In both cases we will have $A=\det R^*$.

\subsection{The chart with one missing coordinate}

For $m\ge6$, impose
\[
                  b_{m-3}=b_{m-2},\qquad L_2=0 .
\]
The row and column of frequency 2 in $R$ then vanish. Prescribe $b_3,\ldots,b_{m-2}$ subject to the displayed equality, and prescribe $z=b_1+b_2$. We have
\begin{align*}
 \Lambda&=z b_{m-2}+\tfrac12\sum_{i=3}^{m-4} b_i b_{m-1-i},\\
 b_1(1-b_3)-b_2(1+b_4)&=\sum_{i=3}^{m-2} b_i b_{i+2}.
\end{align*}
The first line determines $B$ through \eqref{eq:B}, and the second is $L_2=0$. Together with the prescribed sum it determines $b_1,b_2$ rationally near zero.

\begin{lemma}\label{lem:pos}
Both rows admit real parameters with $R^*$ positive definite, $\eta,B>0$, $\eta\ne1$ and the required equalities.
\end{lemma}

\begin{proof}
Begin at $\eta=0$. We then have $B=\Lambda$, $b_{m-1}=\tau=0$ and $R$ diagonal. In the first row set
\[
   b_i=\eps c_i\quad(1\le i\le m-2),\qquad
   c_1>c_2>\cdots>c_{m-2}>0
\]
with rational $c_i$ and $\eps>0$ small. Thus $B$ is a positive constant times $\eps^2$. We have $L_1=1+O(\eps)$ and
\begin{equation}\label{eq:gaps}
          L_k=2(b_{k-1}-b_k)+O(\eps^2),\qquad 2\le k\le m-1.
\end{equation}
The upper frequencies $m<k\le2m+1$, $k\ne2m$, have positive entries because the convolution contains $b_m b_{k-1-m}>0$ and the subtracted sum is empty.

In the second row take $b_i=\eps c_i$ for $3\le i\le m-2$, positive decreasing with equality only in the final pair. Set $z=2\eps c$ with $c>c_3$. Then $b_1,b_2=\eps c+O(\eps^2)$. Besides the deleted entry the only zero first-order gap in \eqref{eq:gaps} occurs at $k=m-2$. At this index
\[
         L_{m-2}=\sum_{i=1}^{m-4} b_i b_{m-3-i}-2b_2 B .
\]
The sum has a positive quadratic leading term and $b_2B=O(\eps^3)$. This proves the required positivity at $\eta=0$. The same definiteness persists for sufficiently small positive $\eta$, by continuity.
\end{proof}

\subsection{A simple zero of the paired determinant}

The parameters at 2 will be chosen independently of the real parameters. This is useful because taking the coefficients small in the ordinary absolute value gives no control over the dyadic square class of the determinant.

\begin{lemma}\label{lem:dyad}
In each of the indicated ranges there are parameters over $\Q_2$ satisfying the chart equations, with $\eta B\ne0$, $A\ne0$ and $-A$ outside the square classes $1,h$.
\end{lemma}

\begin{proof}
At $\eta=0$ we first find a point where precisely one diagonal entry of $R^*$ vanishes and does so simply in a free variable. For $m\ge4$ in the full matrix take $b_i=\eps c_i$ for $2\le i\le m-2$ with strictly decreasing positive rational constants. Solve $L_2=0$ for $b_1$ near zero. Its derivative at the origin is $2$, so $b_1=\eps c_2+O(\eps^2)$. All other entries are nonzero for sufficiently small nonzero $\eps$. Indeed, the proof of Lemma~\ref{lem:pos} gives a nonzero leading coefficient for each of them, since only the first gap was set to zero. For $m=3$ use $b_1=1/2$, $B=1/8$. The simple zero is $L_1=1-2b_1$ and the other entries of $R$ are $7/8,1/4,1/8,1/64$ in order of frequency.

In the chart with frequency 2 deleted keep the same tails as in Lemma~\ref{lem:pos} and now solve $L_3=0$ for $z$. We have
\[
             L_3=z-2\eps c_3+O((|z|+|\eps|)^2)
\]
as a power series at zero, so the solution starts with $z=2\eps c_3+O(\eps^2)$. The only extra vanishing first-order gap is at frequency 3 itself. The quadratic leading term at $m-2$ is still positive, including when $m=6$.

These power series arguments apply over $\Q_2$ as follows. At the origin the rational equations are regular, and the specified partial derivatives are nonzero. The analytic implicit functions over $\R$ and $\Q_2$ have the same formal series over $\Q$, by uniqueness of the coefficient recursion. Every nonzero leading coefficient found above therefore certifies nonvanishing for sufficiently small nonzero dyadic $\eps$.

Fix such a point. The determinant $A$ has a simple zero as a function of $b_1$ or $z$, since the remaining diagonal entries are nonzero. The simple zero continues for sufficiently small nonzero dyadic $\eta$. Now $h=8\eta B$ is nonzero and its square class stays fixed in a neighborhood of this new zero. By the inverse function theorem $A$ takes all values in a neighborhood of zero. Every dyadic square class meets that neighborhood, giving the result.
\end{proof}

Both charts are rational in the indicated free variables, including $\eta$. Positive definiteness is open over $\R$, and the square classes of nonzero entries are locally constant over $\Q_2$. Weak approximation in the free variables gives rational parameters meeting both sets of conditions, as required by Proposition~\ref{prop:targets}.

\section{Two deformations in dimension three modulo four}\label{sec:two}

We give a two-pole construction for $d=4m-1$ with $m\ge12$. With one deformation, keeping two positive entries at the middle frequency while dropping a pair usually fixes $D$ up to squares by the determinant. We instead use two deformations, at $\ell$ and $2\ell$. They leave five special directions. We match two of them into a norm plane and arrange that the other three have controlled Hasse invariant.

Write $m=2\ell$ or $2\ell+1$, $\ell\ge6$. Let $x_0=1$, let $x_1,\ldots,x_m$ be rational and extend by zero. Set $d_j=x_j-x_{j-1}$. In the notation of Section~\ref{sec:deform} take
\begin{align*}
 P&=\sum_{i=0}^m x_i\sin((i+\tfrac12)\delta)
        +2\sin(\delta/2)\big(a\cos(\ell U)+b\cos(2\ell U)\big),\\
 L_j&=\sum_{i+k=j-1}x_ix_k-2\sum_i x_ix_{i+j}
                +2(a^2+b^2)\one_{j=1}.
\end{align*}
The parameters $a,b$ will be negative. Before dividing by $D$, the expansion of $-2P^2$ up to a constant is
\begin{align}
 &\sum_{j=1}^{2m+1} L_j\cos(j\delta)
 -4\big(a\cos(\ell U)+b\cos(2\ell U)\big)\sum_{j=0}^{m+1}d_j\cos(j\delta)\notag\\
 &\quad -(1-\cos\delta)\big[2a^2\cos(2\ell U)+2b^2\cos(4\ell U)
         +4ab\big(\cos(\ell U)+\cos(3\ell U)\big)\big].\label{eq:twowaves}
\end{align}

\subsection{The five exceptional directions}

Use the unshifted cosine and sine functions. Frequencies divisible by $\ell$ can couple only to each other and to the constant. Among the other $r=2m-3$ frequencies let $R$ be the cosine block. Its sine counterpart is congruent to $R$ by a diagonal sign matrix. In fact frequencies that add to a multiple of $2\ell$ have opposite signs in the two blocks, and those that differ by such a multiple have the same signs. Assign $+1$ to residues in $(0,\ell)$ modulo $2\ell$ and $-1$ to residues in $(\ell,2\ell)$.

Impose
\begin{equation}\label{eq:four}
\begin{aligned}
 L_{4\ell}&=2b^2,& L_{2\ell}&=-2a^2-4b,\\
 L_\ell&=-4a(1+b),& b d_\ell&=a d_{2\ell}.
\end{aligned}
\end{equation}
Put
\begin{align*}
 K&=-8a(1+b),& J&=-4a^2-8b,\\
 S&=L_{3\ell}+4ab,& T&=8ab+16a^2 d_{2\ell}^2/K .
\end{align*}
At $4\ell$ only the sine direction survives with entry $4b^2$. The cosine couples to the constant with coefficient $-2b d_{2\ell}$. At $2\ell$ only the cosine survives with entry $J$. At $\ell,3\ell$ the two blocks are
\[
        \begin{pmatrix} K&-4a d_{2\ell}\\
             -4a d_{2\ell}&L_{3\ell}-4ab\end{pmatrix},
        \qquad
        \begin{pmatrix}0&0\\0&S\end{pmatrix}.
\]
Indeed, the two contributions to the off-diagonal cosine entry are $-2a d_{2\ell}$ and $-2b d_\ell$. They cancel in the sine entry by the last condition in \eqref{eq:four}.

\begin{lemma}\label{lem:five}
Suppose $R$ is positive definite, $K,J,S>0$, $d_{2\ell}\ne0$, and
\begin{equation}\label{eq:tworatios}
            J=K v^2,\qquad S-T=z^2S
\end{equation}
for rational $v>0$, $0<z<1$. Suppose also that $K$ is a sum of two rational squares and, for odd $m$, that $-S\det R$ is a nonsquare in $\Q_2$. Then we have a two-pole distance parametrization of dimension $4m-1$.
\end{lemma}

\begin{proof}
The second pivot of the exceptional cosine block is $S-T$. Thus, for $F=2P/\sqrt D$ the mixed form is
\[
      N_D\otimes (R\perp\ang{S})\ \perp\ DK\ang{1,1}\ \perp\ \ang{1}.
\]
The indicated one-variable coefficient at $4\ell$ is nonzero, as required in \eqref{eq:gram}. The $2m-2$ paired blocks together have square determinant. So does $DK\ang{1,1}$, with symbol $(DK,-1)_p=(D,-1)_p$ since $K$ is a sum of squares. At each place the Hasse invariant of the entire form is therefore
\[
          (S\det R,-D)_p(D,-1)_p^m .
\]
Apply Lemma~\ref{lem:choose} with $J$ there equal to one, $A=S\det R$, $s=m$. The positive form is isometric to $I_{4m-1}$.
\end{proof}

\subsection{Rational parameters and the two square conditions}

We first produce $a$ arbitrarily close to zero while leaving the limiting ratio $b/a$ free. Choose arbitrarily small positive rational $t$ with $2-t^4$ a rational square. For existence consider $y^2=x^3-2x$. The point $(2,2)$ has double $(9/4,-21/8)$, so it has infinite order by the Nagell--Lutz theorem. It lies on the identity component of the real curve, a circle group. Its odd multiples are dense there. Their $x$-coordinates belong to $2\Q^{\times2}$. Indeed a secant or tangent with intercept $c$ has product of intersection abscissas $c^2$, and no nonzero multiple can have abscissa zero. Taking abscissas tending to $+\infty$ and writing $x=2/t^2$ gives $(yt^3/2)^2=2-t^4$.

Now let
\[
        a=-t^2,\qquad
        b=\frac{2av^2-a^2}{2-2av^2},\qquad
        K=\frac{4t^2(2-t^4)}{1+t^2v^2}.
\]
For every positive rational $v$ these give $J=K v^2$ and $K$ a sum of two rational squares. Set $\eps=t^{4/3}$ so $a=-\eps^{3/2}$. We keep $\ell$ fixed as $\eps$ tends to zero. All error estimates in this construction may depend on $\ell$.

Begin with $m=2\ell$. Define $c_i=2^{-i}$ for $1\le i\le2\ell-2$ except that $c_\ell=c_{\ell-1}$, and put $c_i=0$ outside this range. Write
\[
 H=\sum_{i=1}^{\ell-1}c_i c_{2\ell-1-i},\qquad
 G=\sum_{i=1}^{\ell-2}c_i(c_{\ell-1-i}-2c_{i+\ell}),\qquad
 \gamma=2H/G .
\]
Both sums are positive term by term. Choose $v$ so that $v^2\to\gamma$. Thus $b\sim-\gamma\eps^{3/2}$. Choose a positive rational $\eta$ with
\[
         \rho=1/\eta-\eta=2-(H/\gamma)\eps^{1/2}+o(\eps^{1/2}).
\]
In particular $\eta\to\sqrt2-1$. Start with rational $x_i=\eps c_i+o(\eps^2)$ for $1\le i\le2\ell-2$ and set
\[
       x_{2\ell-1}=-b/\eta,\qquad x_{2\ell}=-b\eta,\qquad
       x_{\ell-1}=x_\ell-a\rho .
\]
This gives $d_{2\ell}=b\rho$ and the first and last conditions in \eqref{eq:four}. The remaining conditions have errors $o(\eps^2)$. Indeed
\begin{align*}
  L_\ell&=-2a\rho+\eps^2G+o(\eps^2)=-4a(1+b)+o(\eps^2),\\
  L_{2\ell}&=-2b\rho+2\eps^2H+o(\eps^2)=-2a^2-4b+o(\eps^2).
\end{align*}
Here the term in $\rho$ comes from the two summands containing $x_0$ in each convolution and the corresponding difference term. This explains the choice of $\gamma$.

Let $S_0$ denote the current value of $S$. Then
\[
 S_0\sim\eps^2\sum_i c_i c_{3\ell-1-i}>0,\qquad 0<T=O(\eps^3).
\]
Choose $0<z<1$ rational so that $T/(1-z^2)=S_0+o(\eps^2)$. Solve $S=T/(1-z^2)$ first for $x_{\ell+1}$. This equation is affine with coefficient $2x_{2\ell-2}$ and involves neither $x_1$ nor $x_2$. The change is $o(\eps)$. Now solve the two equations for $L_\ell,L_{2\ell}$ for $x_1,x_2$. Since $\ell\ge6$ the two equations are affine in this pair. Their matrix divided by $2\eps$ tends to
\[
   \begin{pmatrix}
     c_{\ell-2}-c_{\ell+1}&c_{\ell-3}-c_{\ell+2}\\
     c_{2\ell-2}&c_{2\ell-3}
   \end{pmatrix}.
\]
Its determinant is $-3c_{\ell+2}c_{2\ell-2}$ by the geometric ratios. The preceding change has modified the two residuals by only $o(\eps^2)$ as each derivative in $x_{\ell+1}$ is $O(\eps)$. Hence the final changes are $o(\eps)$. We have solved all equations exactly in rationals and kept $x_i\sim\eps c_i$ on the indicated interior range.

\subsection{Positivity and the last two directions}

For $m=2\ell$, the diagonal entries of $R$ have the following orders. Each entry divided by its displayed power of $\eps$ tends to a strictly positive limit. Indices divisible by $\ell$ are omitted throughout.
\[
\begin{array}{c|c}
 i & \text{exponent of }\eps\\ \hline
 1 &0\\
 2,\ldots,2\ell-1&1\\
 2\ell+1 &3/2\\
 2\ell+2,\ldots,4\ell-3&2\\
 4\ell-2,4\ell-1&5/2\\
 4\ell+1&3
\end{array}
\]
The first two rows follow from $L_1=1+O(\eps)$ and
$L_i=2\eps(c_{i-1}-c_i)+o(\eps)$ on the second range. The only interior equality of adjacent $c_i$ is at $\ell$. Next $L_{2\ell+1}\sim 2x_{2\ell}$. Higher up the subtracted sum vanishes. Two interior entries contribute up through $4\ell-3$, then an interior and a tail entry contribute, and finally $L_{4\ell+1}=x_{2\ell}^2$.

Divide rows and columns by the square roots of their diagonal entries. We verify that every off-diagonal term in \eqref{eq:twowaves} tends to zero after this operation. Terms with $d_1$ have order $O(\eps^{3/2})$ and couple indices $j-1,j+1$ for $j=\ell,2\ell$. For $d_i$, $i\ge2$, the order is $O(\eps^{5/2})$ and one of $|j-i|,j+i$ is at most $2\ell$ for $j=\ell,2\ell$ and $i\le2\ell+1$. Hence the mean of the two diagonal exponents is at most two. The remaining off-diagonal terms have order $O(\eps^3)$ and couple $j-1,j+1$ for $j=\ell,2\ell,3\ell,4\ell$, with mean exponent at most $11/4$. Thus the normalized matrix tends to the identity, proving positivity for sufficiently small $\eps$.

For $m=2\ell+1$ append $x_{2\ell+1}=w$ to a fixed solution just obtained. Hold $x_{2\ell-1}$ fixed and set
\[
       x_{2\ell}=\frac{b^2-x_{2\ell-2}w}{x_{2\ell-1}},\qquad
       x_{\ell-1}=x_\ell-a d_{2\ell}/b .
\]
This preserves the first and last conditions in \eqref{eq:four}. Repeat the successive affine solutions for $x_{\ell+1},x_1,x_2$ with the same $z$. They are regular rational functions of $w$ near zero and do not change $x_{2\ell-2}$. The old principal block remains positive definite for small real $w$. The two new diagonals have values $2x_{2\ell}w,w^2$. The last row has no off-diagonal term. The penultimate row couples only to frequency 2, with coefficient $O(w)$ from $d_{2\ell+2}$. Its Schur complement is therefore $2x_{2\ell}w+O(w^2)$. This proves positivity for sufficiently small $w>0$ and shows that $S\det R$ has order exactly three at $w=0$. Choose a rational $w$ in that real interval and sufficiently small at 2, prescribing the parity of its dyadic valuation to make the valuation of $S\det R$ odd. This finishes the proof of the hypotheses in Lemma~\ref{lem:five}.

\section{The remaining curves}\label{sec:last}

\subsection{One deformation in small dimensions}

The coefficients below are given without the normalization $b_0=1$. A common rescaling changes all form entries by a square. For $d=14,18$ use the second row of Proposition~\ref{prop:targets} with the following data.
\[
\begin{array}{c|r|l|c}
 d&\tau&(b_0,\ldots,b_m)&(-A,h)\text{ in }\Q_2^\times/\Q_2^{\times2}\\ \hline
 14&29820&(419468,155296,105861,41748,21300)&(3,10)\\
 18&230&(105008,15333,13126,13126,23,2300)&(2,1)
\end{array}
\]
Here $g=0$, $b_{m-1}b_m=\tau^2$ and $\eta=\tau/b_m$.  In both cases $R$ has rank $2m-2$ and is positive semidefinite.

For $d=4m-1$, $3\le m\le11$, we retain both middle coordinates and delete a pair from $R$. In the next table $Z=1$ except for $d=43$, where $Z=438$.
\[
\begin{array}{c|r|r|l}
 d&\tau&D&(b_0,\ldots,b_m)\\ \hline
 11&1275&3718176589&(160850,6434,3825,425)\\
 15&90&45479&(1760,432,378,180,45)\\
 19&-27&260102839&(1985,396,324,288,81,9)\\
 23&16&30401&(1909,344,280,184,184,8,32)\\
 27&2&249&(630,60,50,45,36,36,1,4)\\
 31&4&4971777&(293,94,66,56,30,10,10,8,2)\\
 35&10&2416479873&(2452,340,265,225,195,125,80,80,20,5)\\
 39&-4&3755038377&(4204,68,65,57,47,36,32,25,25,16,1)\\
 43&4&789477&(2099,50,46,42,38,34,28,24,20,20,8,2)
\end{array}
\]
In these rows $g,h>0$, $R$ is positive semidefinite of rank $2m-2$ and \eqref{eq:block} is standard. For the last row $(438,-789477)_p=1$ at each place, so the required phase exists. The finite tests are described at the end of this section.

\subsection{Cubic denominators in dimensions four and five}

Set $H(x)=(1+x^2)^3$ and
\[
  P(x,y)=(x-y)\big(A+B(x^2+y^2)+Cxy+Ex^2y^2\big).
\]
Define $V(x)=P(x,0)^2$ and let $G$ be the coefficient matrix on positive powers of the two variables in
\[
           \tfrac12\big(V(x)H(y)+V(y)H(x)-P(x,y)^2\big).
\]
There are no terms involving a single variable. The odd powers $1,3,5$ and the even powers $2,4,6$ give separate blocks $G_o,G_e$.
\[
 \begin{array}{c|rrrr|c|cc}
    d&A&B&C&E&D&\rk G_o&\rk G_e\\ \hline
    4&221&185&40&125&1&2&2\\
    5&31&19&72&79&2&3&2
 \end{array}
\]
In both cases $G_o\perp DG_e$ is standard on its quotient and the even coefficient vector of $V$ lies outside the image of $G_e$. Put
\[
      x=\frac{t^2-D}{2t\sqrt D},\qquad
      1+x^2=\frac{(t^2+D)^2}{4Dt^2},
\]
and define $y$ likewise using $s$. Take as functions the odd powers of $x$ times $\sqrt D/H(x)$ and the even powers times $1/H(x)$. These functions are rational over $\Q$, with no poles at zero or infinity. Their Gram form $G_o\perp DG_e$ gives squared norm $DV(x)/H(x)$ by specialization at $y=x$. The squared distance is
\[
             \frac{D P(x,y)^2}{H(x)H(y)} .
\]
Its square root is rational up to sign since $\sqrt D P(x,y)$ is rational and $(1+x^2)(1+y^2)$ is a rational square. Multiplying the lifted functions by $H$ proves independence by the condition on $V$ and the nonzero constant coefficient of $H$.

\subsection{Two square classes in dimensions seven through nine}

Take the six index pairs
\[
       (5,-5),\ (5,-1),\ (5,3),\ (3,-3),\ (3,1),\ (1,-1).
\]
Using the six entries of a row below, extend the coefficients by
$p_{ij}=-p_{ji}=-p_{-i,-j}$, putting zero elsewhere. Define
\[
         2iP=\sum_{k,l}p_{kl}\exp\big(i(k\theta+l\phi)/2\big).
\]
Choose an angle $\theta_0$ by $\cos\theta_0=\sqrt u\,a$ and
$\sin\theta_0=\sqrt v\,b$.
\[
\begin{array}{c|l|rr|c|c}
 d &\text{coefficients}&u&v&(a,b)&\text{four ranks}\\ \hline
 7&(1,8,-1,3,20,164)&86&43&(3/43,5/43)&2,1,3,1\\
 8&(1,12,3,9,-18,450)&1&7&(1,0)&3,0,3,2\\
 9&(4,6,0,8,-8,51)&1&1&(1,0)&3,1,3,2
\end{array}
\]
Set $\theta=\theta_0+2\rho$ with
$e^{i\rho}=(t+i\sqrt{uv})/(t-i\sqrt{uv})$, and use the same shift for $\phi$. Since $4\mid k+l$ in every term, $P/\sqrt{uv}$ is rational over $\Q$. In fact $e^{2i\theta_0}$ has rational real part and imaginary part in $\sqrt{uv}\,\Q$.

Write $C,S$ for the cosine and sine blocks of the mixed part of $-2P^2$ in the unscaled angles, and let $w$ denote its one-variable cosine vector. Each block separates into odd and even frequencies. For odd $j$, $\cos(j\theta)/\sqrt u$ and $\sin(j\theta)/\sqrt v$ are rational, and for even $j$ use $\cos(j\theta)$ and $\sin(j\theta)/\sqrt{uv}$. Thus with $F=2P/\sqrt{uv}$ the mixed form, up to rational squares, is
\[
              v C_o\perp uv C_e\perp u S_o\perp S_e .
\]
It is standard of the four ranks indicated, and $w$ lies outside the image of $C$. The functions are regular except at the two roots of $t^2+uv$.

\subsection{A curve with two poles in dimension ten}\label{sec:ten}

A useful way to prevent a pole at infinity is to prescribe the norm first. We send one point of the curve to the origin and prescribe its squared distance to the moving point to be proportional to $x=1/(1+t^2)$. This makes the sphere test particularly simple. The coordinate functions must span ten directions, yet they must not span $x$.

For $x=1/(1+t^2)$ and $y=1/(1+s^2)$ consider the signed distance
\[
        \sqrt{Dxy}\,\big(t h(x,y)-s h(y,x)\big),
\]
where $h(0,y)=1$ and the choice of square root will be specified below. Define two symmetric polynomials
\begin{align*}
 O(x,y)&=h(x,y)h(y,x),\\
 E(x,y)&=1+\frac{1-x}{2x}\big(1-h(x,y)^2\big)
           +\frac{1-y}{2y}\big(1-h(y,x)^2\big).
\end{align*}
The condition at $x=0$ makes each division exact. As $t^2=(1-x)/x$, we have
\begin{align}
 E(x,x)+t^2 O(x,x)&=1/x,\nonumber\\
 x+y-2xy\big(E(x,y)+tsO(x,y)\big)
     &=xy\big(t h(x,y)-s h(y,x)\big)^2 .\label{eq:inv10}
\end{align}
Thus the two coefficient matrices, one for the even coordinates and one for the odd coordinates, can be tested separately.

To see how to reduce their ranks, write
\[
 U(X)=X^2+qX+b,\qquad
 h(x,y)=1+\tfrac85xy+\tau xU(x)U(y)(y-\tfrac12).
\]
Both matrices have indices $0,\ldots,6$. In $O$, row $5$ is $(2q-1/2)$ times row $6$. In $E$, it is $(2q-1)$ times row $6$. The shift by $1/2$ in $h$ makes these two dependencies hold simultaneously. To lose one more direction in each block, take
\[
 q=-\tfrac12-\tfrac85 b,\qquad \tau=\frac{1152}{288b^2+80b+75}.
\]
One can find this choice by setting the two principal minors on $0,1,2,3,4,6$ equal to zero. The odd equation, after removing a power of $\tau$, is linear in $\tau$. In the even equation the substitution produces the factor $(16b+10q+5)^2$.

For the arithmetic test we specialize to
\[
 b=\frac{19}{16},\qquad q=-\frac{12}{5},\qquad
 \tau=\frac{9216}{4609},\qquad D=13\cdot317\cdot419=1726699 .
\]
Write $E,O$ also for the coefficient matrices. Both are positive semidefinite of rank five. The minor on $1,2,3,4,6$ is positive in each case. More explicitly, with $a=2\cdot115225^2$, these principal minors are
\begin{align*}
 \det(aO)_{1,2,3,4,6}&=2^{59}3^{10}5^{16}11^5 19^2 419^5,\\
 \det(aE)_{1,2,3,4,6}&=2^{59}3^{10}5^{14}11^5 13^3 317\,419^4 .
\end{align*}
The product has square class $D$. The local test below gives $DE\perp O\simeq I_{10}$ on the quotient. The function \texttt{compact\_ten} in the accompanying verification file checks the ranks, positivity and local symbols by integer arithmetic.

Put $v(x)=(1,x,\ldots,x^6)^T$. Use $xv(x)$ and $\sqrt D\,t x v(x)$ in this rational realization of $DE\perp O$. The identities \eqref{eq:inv10} give squared norm $Dx$ and the required squared distance. Now put
\[
 t=\frac{r^2-D}{2r\sqrt D},\qquad
 x=\frac{4Dr^2}{(r^2+D)^2},\qquad
 \sqrt x=\frac{2r\sqrt D}{r^2+D}
\]
and make the same substitution for $s$ with a second parameter. These signed square roots give a rational distance function. Every coordinate is rational in $r$ and regular away from the roots of $r^2+D$, including at $0$ and infinity.

The two lists of functions before taking the quotient are independent by parity and the distinct powers of $x$. All vanish at infinity, so the constant adds one dimension. Finally $x$ is absent from the span of the even coordinates, since deleting index $0$ from $E$ preserves rank five. This proves \eqref{eq:ind} and completes the construction.

\subsection{A curve with one additional real pole in dimension six}

Set $D=2795$, $q=17850625$, $m=2$, and let $e^{i\theta}=(t+i\sqrt D)/(t-i\sqrt D)$. For $c_j(t)=\cos(j\theta)$ and $s_j(t)=\sin(j\theta)/\sqrt D$ take
\[
 qT=\begin{pmatrix}39803904&-18786816\\2861568&13436928\end{pmatrix},
 \qquad qf=\binom{-9119488}{12904704}.
\]
Use the first $m$ functions in each column $s,c$. Put $v=f+T\mathbf 1$ with $\mathbf 1$ the column of ones and set
\begin{align*}
 X_0(t)&=t-Dv^Ts(t),\\
 F(t,u)&=t-u-D f^T(s(t)-s(u))\\
       &\qquad -D\big(s(t)^T T c(u)-s(u)^T T c(t)\big).
\end{align*}
For a function $a$ write $\Delta a=a(t)-a(u)$ and use $c_*,s_*$ for the longer columns up to index $2m$. With $q_0=16q^2$ we have integral symmetric matrices $C,S$ satisfying
\begin{equation}\label{eq:res}
 \frac{q_0}{D}\big(F^2-(\Delta X_0)^2\big)
      =(\Delta c_*)^T C\,\Delta c_*+D(\Delta s_*)^T S\,\Delta s_* .
\end{equation}
Here $DC\perp S$ is standard on its quotient and the ranks of $C,S$ are three and two, respectively. The factor $q_0$ is a square. Including $X_0$ gives six independent coordinates together with the constant. Only $X_0$ has a pole at infinity, and the squared norm has a double pole there.

Here are the details for obtaining and checking \eqref{eq:res}. Substitute $t=\sqrt D\,x$ and $u=\sqrt D\,y$. After division by $D$ the residual is independent of $D$, and we work with $D=1$. In $F-\Delta X_0$, the remaining products are $s_j(t)(1-c_k(u))$ and their transposes. Multiplying by $t-u$ preserves the trigonometric polynomial form since
\begin{align*}
   t s_j(t)&=1+c_j(t)+2\sum_{i=1}^{j-1}c_i(t),\\
   t(1-c_j(t))&=s_j(t)+2\sum_{i=1}^{j-1}s_i(t).
\end{align*}
Thus the residual has frequencies at most $2m$ in each argument. Simultaneous sign reversal leaves it unchanged. Polarize at zero by taking half the sum of the two values with one argument zero minus half the original value. Evaluate its even and odd parts on $1,\ldots,2m$ and invert the evaluation matrices for $c_*(t)-c_*(0)$ and $s_*(t)$. This gives $C,S$ after multiplication by $q_0$. Check \eqref{eq:res} on the entire grid $-2m,\ldots,2m$ in each argument. Since these are $4m+1$ distinct angles the check is an identity.

\subsection{Finite arithmetic checks}

All entries in the calculations above can be obtained by multiplication of polynomials. For the trigonometric tables write $w_{ij}$ for the coefficients of $(2iP)^2$ in integer frequencies. Before inserting phase and scale the mixed cosine and sine coefficients are
\[
       C_{ij}=w_{i,-j}+w_{ij},\qquad S_{ij}=w_{i,-j}-w_{ij}
       \qquad (i,j\ge1).
\]
The one-sided cosine coefficients are $w_{i0}$. In the single-deformation table compute at zero phase, multiply the cosine block by $D$, and multiply both entries at $m$ by $Z$ as in Proposition~\ref{prop:block}. To test a one-sided vector $w$ against a positive semidefinite block $C$ one may check that $C+ww^T$ has larger rank.

For each integral block use symmetric elimination with successive nonzero positive principal minors $d_1,\ldots,d_r$, starting with $d_0=1$. A zero pivot must have zero remaining row. The quotient is diagonal with square classes $d_{i-1}d_i$. Check that the product of the terminal minors is a square. For the Hasse invariant it suffices to check the primes dividing twice that product, since at every other odd prime the nonsingular principal representatives are unimodular. For $a=p^l u,b=p^j v$ with $u,v$ units, the exponents of $-1$ in the Hilbert symbol are
\begin{align*}
 e_p(a,b)&=lj(p-1)/2+j\chi_p(u)+l\chi_p(v) &&(p\text{ odd}),\\
 e_2(a,b)&=(u-1)(v-1)/4+l(v^2-1)/8+j(u^2-1)/8 .
\end{align*}
Here $\chi_p$ is zero on square units and one otherwise for odd $p$, and in the last formula units are read modulo eight. The sum over unordered pairs of diagonal entries is even at each required place. The program \texttt{verify.py} performs these tests, including the two dyadic classes for $d=14,18$, the norm test for $d=43$ and the polynomial identities in Section~\ref{sec:small}. Its scope is the finite calculations.

\begin{proof}[Completion of the unconditional theorems]
Section~\ref{sec:small} supplies dimension three. This section supplies $4$ through $11$, the two additional cases $14,18$, and $4m-1$ for $3\le m\le11$. Sections~\ref{sec:deform} and \ref{sec:param} give $4m,4m+1$ for $m\ge3$ and $4m-2$ for $m\ge6$. Section~\ref{sec:two} gives every remaining $4m-1$. All the curves used for this conclusion have just the two allowed poles except in dimensions three and six, where the only additional pole is at infinity. Apply Lemma~\ref{lem:arc} and Proposition~\ref{prop:norm}.
\end{proof}

\section{Lower bounds for integer distances}\label{sec:lower}

Write $u(H)=\log H/\log\log H$ for $H\ge 16$. In this section we use weak Bombieri--Lang, in the form that the rational points of any positive-dimensional smooth projective geometrically integral variety of general type over a number field are not Zariski dense. We use two consequences.

\begin{enumerate}
\item Caporaso, Harris and Mazur \cite{CHM} bound the number of rational points of a smooth projective geometrically integral curve over $\Q$ of genus at least two in terms of its genus alone.
\item By Zhang and Yang \cite[Theorem~1.2]{ZY}, after choosing an affine frame from a rational distance set in $\R^d$, its rational coordinate vectors, apart from $O_d(1)$ exceptions, lie on $O_d(1)$ geometrically integral curves over $\Q$ of bounded degree and geometric genus zero or one. Each such curve contains infinitely many rational points at pairwise rational distances in the given metric.
\end{enumerate}

The rank hypothesis of Theorem~\ref{th:lower} is used only on curves of genus one. One sufficient pair of inputs is the rank equality in Birch--Swinnerton-Dyer over $\Q$ and the Riemann hypothesis for elliptic curve $L$-functions over $\Q$, by Mestre's estimate for the analytic rank \cite[p.~306]{Ulmer}. For recent accounts claiming these inputs see \cite[Theorem~1.1]{BSD} and \cite[Part VII]{ATC}, respectively, using modularity for the latter. We keep the hypotheses explicit. Section~\ref{sec:alternative} gives a separate route that dispenses with the rank estimate.

Let the diameter be $M$ and set $H=\max(16,M)$. We shall bound the size of a noncollinear set by $\exp(O_d(u(H)))$. We use the elementary estimates
\[
 \omega(m)=O_C(u(H)),\qquad \log \tau(m)=O_C(u(H))\qquad (1\le m\le H^C),
\]
where $\omega$ counts distinct prime factors and $\tau$ counts positive divisors. Indeed the primes below $\sqrt{\log H}$ contribute $O_C(\sqrt{\log H}\log\log H)$ to the second bound. The total multiplicity of the remaining primes is $O_C(u(H))$.

A line containing at least two points of the set can be treated directly, as in \cite[Proposition~1.5]{GIP}. Use signed distance along the line and put two points at $0$ and $l>0$. An off-line point at distances $r_0,r_l$ from these two has projection $b/(2l)$ and altitude $h>0$, where $b=l^2+r_0^2-r_l^2$. A point of the set on the line has integral coordinate $t$. Its distance $m$ to the off-line point satisfies
\[
       (2lm-2lt+b)(2lm+2lt-b)=4l^2r_0^2-b^2.
\]
Both factors are positive and their difference determines $t$. The right side is a positive integer at most $4H^4$.

To obtain integral coordinates in general, translate one point to the origin and take a basis $v_1,\ldots,v_a$ of the span from the other points. The matrix $B=(2\ang{v_i,v_j})$ and the column $b_x=(2\ang{v_i,x})_i$ have integral entries of size $O(H^2)$ by polarization. Each vector
\[
                  z_x=\operatorname{adj}(B)b_x
\]
is integral of size $H^{O_d(1)}$. In these coordinates squared distance is given by the rational positive definite form with matrix $B/(2\det(B)^2)$. The common dilation by $\det B$ preserves all the curve assertions above. When the set already lies in $\Z^d$, we may instead retain its translated coordinates and the ordinary Euclidean form.

\subsection{Uniform control of the curves}

We record why the primes that arise below can be controlled even when the curve depends on all the points. The height of an integral tuple is the maximum of one and the absolute values of its entries. In the next lemma the ambient dimension and all degree bounds are fixed.

\begin{lemma}\label{lem:models}
Let $C\subset\mathbb P^a_{\Q}$ be a geometrically integral curve of degree at most $b$, meeting the standard affine chart. Suppose that $C$ contains more than $b^2$ distinct integral affine points of height at most $H^c$, with $c$ fixed. Let $T$ be its smooth projective normalization and $D$ the reduced inverse image of the hyperplane at infinity. Then the following assertions hold, with constants depending only on $a,b,c$.
\begin{enumerate}
\item Off a set $S$ of rational primes with $\prod_{p\in S}p\le H^{O(1)}$, $T$ has a smooth projective model with geometrically integral fibers. The map to $\mathbb P^a$ extends, and $D$ extends to a finite étale divisor supported over infinity. The same conclusion holds on the smooth projective model of a geometrically connected double cover
\[
                 y^2=F(x)
\]
of $T$, with the composite map to $\mathbb P^a$ and its own reduced divisor at infinity, for a polynomial $F$ of bounded degree and integral coefficients of height $\le H^c$. Here $S$ may depend on $F$ and the constants may also depend on its degree bound.
\item If $T$ has genus zero and three of the indicated points are smooth on $C$, use their preimages to mark $T$ as $\mathbb P^1$. The map to $\mathbb P^a$ is given by coprime integral binary forms of degree $\deg C$ and height $H^{O(1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
A form of degree $b$ through the indicated points vanishes on $C$ by Bézout. These forms cut out $C$ set-theoretically. Indeed, a point outside a space curve can be projected away from its image in the plane by choosing a general projection center. More explicitly, choose a codimension-two linear subspace through the point missing $C$ and project from a hyperplane of this subspace avoiding the point. The plane image has degree at most $b$. Pull back its equation and raise the degree if necessary by a linear form nonzero at the point. The plane case is immediate, as is the case of ambient dimension one. A basis of the kernel of the evaluation matrix can be taken integral of height $H^{O(1)}$ by minors of bounded order.

Here are details of the uniformity argument. Regard the coefficients of these equations as coordinates on one of finitely many affine parameter spaces over $\Q$. Include the coefficients of $F$ or the three marked points when needed. On a finite stratification by locally closed sets the required models and maps are families of finite presentation. We explain this spreading step to account for singular curves and for multiple roots of $F$.

Work over the generic point of an irreducible closed subset of the parameter space. Take the reduced common zero locus, and, in the cover case, the reduced closure of the affine graph defined by $y^2=F(x)$ in $\mathbb P^a\times\mathbb P^1$. In characteristic zero these operations agree with geometric reduction and closure. After shrinking the base they give the reduced loci on every fiber. Indeed, spread the reduced closed subscheme, use generic flatness and geometric reducedness, and discard the images of any differences of supports by constructibility. For the closure one also keeps the affine part dense, by removing any fibers with a component in the complement. Equivalently, in the integral curve case it suffices to keep the fibers geometrically integral and the affine open nonempty. Fiber dimension and geometric integrality can be tested by constructible conditions \cite{Stacks}. Discard strata with the wrong generic type after shrinking.

Normalize the generic projective curve. Its finite birational map, smooth projective source and reduced boundary spread over a smaller nonempty open. One keeps the source geometrically integral, the map finite and an isomorphism over a dense open in each fiber, and the boundary finite étale with support the inverse image of infinity. For example, spread the inverse on a dense open and remove the locus where this open misses a fiber. Equality of the two boundary supports is checked by the same constructibility argument. This gives the desired normalization fiber by fiber. In genus zero the three smooth marks lift to disjoint sections after shrinking. The unique parameter sending them in order to $0,1,\infty$ on the generic fiber and the binary forms of the resulting map spread as well. Keep the forms free of common zeros. Noetherian induction on the omitted closed sets finishes the stratification.

Cover the strata by finitely many affine locally closed charts defined by equations and nonvanishing of polynomials. All the families just constructed spread over $\Z[1/m]$ for a fixed $m$ on each chart, by finite presentation and shrinking $\operatorname{Spec}\Z$ \cite{Stacks}. This last shrinking suffices since the failure loci have constructible images missing the generic point of $\operatorname{Spec}\Z$. For an integral input of height $H^{O(1)}$ invert also the nonzero values of the defining inequations, after clearing their fixed denominators. Their product has absolute value $H^{O(1)}$. This proves (i). The coefficients in (ii) are given on these charts by fixed regular functions. Clearing their denominators at the input gives the asserted height.
\end{proof}

In particular $|S|=O(u(H))$. An integral affine point which lifts to a rational point of the smooth curve reduces outside the boundary at every prime outside $S$. Indeed its section extends by properness and its image has first homogeneous coordinate a unit. This does not require smooth reduction of the image point on the original curve. Throughout we can set aside the $O_b(1)$ singular points of $C$, by the genus bound for a plane projection.

\subsection{Rational curves}

The simplest obstruction to a small diameter is the number of poles. We first rule out the case in which all poles are real.

\begin{lemma}\label{lem:real-poles}
Let $C$ be a geometrically integral rational curve over $\Q$ with an infinite set of rational points at pairwise rational distances for a fixed rational positive definite form $q$. If every point at infinity on its normalization is real, $C$ is a line.
\end{lemma}

\begin{proof}
Discard the singular points and parametrize by $X$ on $\mathbb P^1$ over $\Q$. For each point $A$ of the set put $f_A=q(X-A)$. The union of the odd-order supports of the $f_A$ on $\mathbb P^1_{\C}$ has size at most four. Indeed, take any finite list and adjoin all its square roots. Away from zeros and poles the resulting fiber product has infinitely many rational points by the distance condition. Some geometrically integral component has infinitely many such points, so its smooth completion has genus at most one by Faltings' theorem \cite{Fal}. Over $\C$ the associated function field is the common multiquadratic extension, with ramification index two exactly on the indicated union. Riemann--Hurwitz gives the bound for each list and hence for the whole union.

Pass to an infinite subset with the same odd-order support. Since every divisor of degree zero on the projective line is principal, the quotients $f_A/f_{A_0}$ are squares over $\C(t)$. On a single smooth projective curve over $\C$, of degree at most two over the parameter line, take roots $g_A^2=f_A$. At a real pole of $X$ of order $h$ the leading coefficient vector is real and nonzero. Its $q$-value is positive, so $f_A$ has order $-2h$ and leading coefficient independent of $A$. At all places over such poles we can arrange identical leading coefficients of the $g_A$ by passing to one of finitely many sign patterns.

For $A,B$ in this subset, the pole order of $f_A-f_B$ is at most that of $X$, whereas $g_A+g_B$ has exactly the pole order of $X$. Thus $g_A-g_B$ is regular there and also everywhere else. It is constant. Write $g_A=g_{A_0}+c_A$ with a possibly reselected $A_0$. Evaluation over the parameter of $B$ gives
\[
                      q(A-B)=(c_A-c_B)^2.
\]
All differences $c_A-c_B$ are real. Every triple realizes equality in the triangle inequality in some order, so the infinite subset is collinear. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:twodiv}
With the notation of Lemma~\ref{lem:models}, suppose that $T$ has genus zero and $\#D(\C)\ge2$. The number of integral affine points on $C$ of height at most $H^c$ is at most $\exp(O(u(H)))$.
\end{lemma}

\begin{proof}
We can assume there are three smooth marked points as in that lemma. Write $G,F_1,\ldots,F_a$ for the homogeneous coordinate forms, with $G$ the denominator. For a smooth point with parameter $[v:w]$ in coprime integers, $|v|,|w|\le H^{O(1)}$ by the rational root test applied to a nonzero form $F_i-x_iG$. Moreover $G(v,w)$ divides every $F_i(v,w)$.

There is a fixed nonzero integer $m$ of size $H^{O(1)}$ divisible by every such $G(v,w)$. On each of the charts $w=1$ and $v=1$ the forms generate the unit ideal over $\Q$. The extended Euclidean algorithm gives a Bézout identity of bounded degree. Solving its coefficient equations by minors clears denominators at cost $H^{O(1)}$. Homogenizing gives a nonzero integer multiple of a power of $w$ and likewise one of a power of $v$ in the integral ideal. Take the product of these two integers and use coprimality.

After a change in $\mathrm{SL}_2(\Z)$ from a bounded list, we have $a_0=G(1,0)\ne0$. If $e=\deg G$, in the splitting field $K$ we have
\[
              a_0^{e-1}G(v,w)=\prod_{i=1}^e(a_0 v-\beta_i w).
\]
The $\beta_i$ are algebraic integers, all of whose conjugates have absolute value $H^{O(1)}$ by the root bound. Two of them are distinct. Each of the corresponding two factors is an algebraic integer dividing the fixed integer $a_0^{e-1}m$, with all archimedean absolute values at most $H^{O(1)}$. The field degree is at most $b!$.

For an integer $N\ne0$ the number of ideal divisors of $(N)$ is at most $\tau(|N|)^{[K:\Q]}$, by factoring each rational prime. For a given ideal the possible generators here differ by units. Their logarithmic absolute values lie in a box of side $O(\log H)$, since the norm is a nonzero integer. Logarithms of distinct units modulo torsion are separated by a positive distance depending only on the degree bound, by Northcott finiteness and the characterization of height zero. The size of the torsion group is bounded for the same reason. Thus there are only $(1+\log H)^{O(1)}$ generators per ideal. The two factors, taken in order, determine $(v,w)$, giving the claim.
\end{proof}

\subsection{Curves of genus one}

We give an argument that uses the rank over $\Q$ alone, even if no point at infinity is rational.

\begin{lemma}\label{lem:ell}
Assume weak Bombieri--Lang. Let $E/\Q$ be an elliptic curve with good reduction off a finite set $S$ containing $2$. Let $D$ be a nonempty reduced rational effective divisor of degree $e$ whose closure is finite étale on the good model off $S$. The number of points of $E(\Q)$ avoiding $D$ modulo every prime outside $S$ is
\[
                         O_e(2^{\rk E(\Q)+|S|}).
\]
\end{lemma}

\begin{proof}
There are at most $4\cdot 2^{\rk E(\Q)}$ cosets modulo $2E(\Q)$. For each coset write $u(Q)=P+2Q$ with $P$ a representative. The divisor $u^*D$ is reduced of degree $4e$ and its class is twice a rational class. Indeed, for the origin $O$, pull back the degree-zero class of the translate of $D$ by $-P$ minus $e[O]$ under $[2]$. On $\operatorname{Pic}^0$ this is multiplication by two, and $[2]^*[O]\sim4[O]$ since the sum of the four two-torsion points is $O$. Riemann--Roch now gives a rational effective divisor $A$ of degree $2e$ and a rational function $f$ with
\[
                      \operatorname{div}(f)=u^*D-2A.
\]

Outside $S$ the morphism $u$ extends and is étale. Each vertical component of the divisor of $f$ on this model is a multiple of a whole fiber, because the fibers are integral. Multiplying by a rational constant removes all such components. If $u(Q)$ avoids $D$ in every good fiber outside $S$, then for $Q\notin\operatorname{supp} A$ the valuations of $f(Q)$ outside $S$ are even, by pulling the divisor back along the section $Q$. This leaves at most $2^{|S|+1}$ square classes, including the choice of sign.

Each class $a$ yields the smooth completion of $a y^2=f$ over $E$. Its $4e$ branch points give geometric connectedness and genus $1+2e$. The uniform bound of \cite{CHM} applies to each twist. Accounting also for at most $2e$ points on $A$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lower}]
Apply the covering of Zhang and Yang in the coordinates above. Lines have already been counted. On any other component of genus zero Lemma~\ref{lem:real-poles} supplies a nonreal conjugate pair and Lemma~\ref{lem:twodiv} applies. On a component of genus one with sufficiently many points, choose a smooth rational point as origin on the normalization. Lemma~\ref{lem:models} gives good reduction outside $S$, enlarged to include $2$, and a divisor as in Lemma~\ref{lem:ell}. The smooth proper model with this section is an elliptic scheme. The conductor satisfies
\[
              N_E\le 2^8 3^5 \prod_{p\in S,\ p>3}p^2\le H^{O_d(1)}
\]
by the local conductor bounds \cite{Silverman}. Thus the rank hypothesis gives $\rk E(\Q)=O_d(u(H))$. Lemma~\ref{lem:ell} completes the count. Summing over the bounded number of curves gives $\log n=O_d(u(H))$. In particular $\log\log H\ge\log\log n-O_d(1)$, and substitution gives $\log M\gg_d L(n)$.
\end{proof}

\section{Characterization of the first order of growth}\label{sec:alternative}

In this section we assume the truncated inequality in \cite[Theorem~A]{VO}. With empty divisor it implies weak Bombieri--Lang. Indeed, on a smooth projective variety of general type take the big bundle to be the canonical bundle and take rational points over the base field. The inequality bounds the canonical height outside a proper closed set. The height of a big bundle dominates a positive multiple of an ample height up to a bounded error off a further proper closed set, giving the assertion by Northcott finiteness.

The additional input is the following pair of estimates of Goel \cite[Theorems~1.1 and 1.2]{Goel} under this same inequality. Fix a bound on $[K:\Q]$. For every $\epsilon>0$ the two counts below are $O_\epsilon(\exp(\epsilon|S_K|))$, uniformly in the number field $K$ of bounded degree, the elliptic curve, and the finite set $S_K$ of finite places.
\begin{enumerate}
\item Count the points of an elliptic curve over $K$ which avoid its origin modulo every place of good reduction outside $S_K$.
\item Count pairs of $S_K$-units $u,v$ with $u+v=1$.
\end{enumerate}
The uniformity in the field and the subexponential dependence on the number of places are both important.

\begin{lemma}\label{lem:negligible}
Consider one of the smooth curves in Lemma~\ref{lem:models}, including the double covers, with its map to projective space. If the genus is positive, or if there are at least three geometric points over infinity, the number of rational points mapping to integral affine points is
\[
                     O_\epsilon(\exp(\epsilon u(H)))
\]
for every $\epsilon>0$. The constants also depend on the fixed bounds in that lemma.
\end{lemma}

\begin{proof}
The degree of the map to projective space is bounded by $2b$ in the sense of the degree of the hyperplane pullback. The genus is bounded by the plane genus bound and Riemann--Hurwitz, since the pole divisor of the polynomial defining the double cover has degree at most $b\deg F$. For genus at least two apply \cite{CHM}.

Pass to a field $K$ of bounded degree splitting the boundary, and let $S_K$ consist of all places over the primes excluded in Lemma~\ref{lem:models}. Its size is $O(u(H))$. The boundary points now extend to disjoint sections since their union is finite étale. In genus one take one of them as origin. The good model with this origin computes reduction in the first estimate of Goel. In genus zero use three of the sections as $0,1,\infty$. Over the local ring of each place outside $S_K$ a smooth proper genus-zero curve with three disjoint sections has this marked isomorphism with the projective line. Indeed one section gives the degree-one linear system and the other two fix the coordinate. By uniqueness this is the same coordinate on the generic fiber at all places. An integral image therefore gives a parameter $t$ for which $t,1-t$ are $S_K$-units. Apply the second estimate. In each case adjust $\epsilon$ by the constant in $|S_K|=O(u(H))$.
\end{proof}

Together with the line estimate and Lemmas~\ref{lem:real-poles} and \ref{lem:twodiv}, this already proves the lower bound of Theorem~\ref{th:lower} under the present hypothesis alone. To prove the converse direction in Theorem~\ref{th:alternative} we must recover a distance identity over $\Q$ from a large finite set. A square root on the normalization itself need not exist. The next argument shows that at most one common quadratic extension is needed.

\begin{proof}[Proof of Theorem~\ref{th:alternative}]
Suppose $\log D_d(n)\le C L(n)$ along an unbounded sequence. Take minimizing clusters and translate a point to the origin. Write $H=\max(16,D_d(n))$. Then $H\to\infty$ and $u(H)=O_C(\log n)$. By \cite[Theorem~1.2]{ZY}, one geometrically integral curve $C_0$ of bounded degree contains a subset $\mathcal A$ of $\gg_d n$ smooth points of each sufficiently large cluster, and supports an infinite rational distance set. We use here the ordinary coordinates of the translated cluster, which are related to the affine frame by an invertible rational map since the cluster spans $\R^d$. General position rules out a line.

Lemma~\ref{lem:negligible}, with $\epsilon$ small in terms of $C,d$, bounds its count by $O_{C,d}(n^{1/2})$ whenever it applies. Thus the normalization $T$ has genus zero and at most two geometric points over infinity. Lemma~\ref{lem:real-poles} shows there are exactly two, a nonreal conjugate pair $P,\overline P$. The smooth points give $T\simeq\mathbb P^1_{\Q}$. Write $X$ for the coordinate functions on $T$.

For each $A\in\mathcal A$ put
\[
                         f_A=\norm{X-A}^2.
\]
The polynomial defining this function in the affine coordinates has degree two and integral coefficients of height $H^{O(1)}$. Suppose first that its odd-order support is nonempty. The smooth double cover $T_A$ given by $y^2=f_A$ is geometrically connected, and over every point of $\mathcal A\setminus\{A\}$ it has two rational points. Hence Lemma~\ref{lem:negligible} applies with the same constants for every $A$ to rule out positive genus or more than two geometric points over infinity. Each of $P,\overline P$ must therefore be ramified. Riemann--Hurwitz gives exactly two branch points, leaving no other odd orders. In the remaining case the odd-order support is empty from the outset.

Take $T'=T_A$ for any one of the branched covers just obtained if there is one, and $T'=T$ otherwise. It has genus zero with a rational point and precisely two nonreal points over infinity. Every $f_B$ for $B\in\mathcal A$ now has even divisor on $T'$. A rational function with even divisor on $\mathbb P^1_{\Q}$ is a rational constant times a square, by taking the half divisor. Evaluation over another point of $\mathcal A$ where the value is nonzero makes the constant a square as well. There are rational lifts of at least $|\mathcal A|-1$ distinct image points.

In a rational coordinate on $T'$ let $Y$ denote the composite parametrization. The rational function
\[
                      R(t,s)=\norm{Y(t)-Y(s)}^2
\]
has bounded bidegree and is a square in $\Q(t)$ at an unbounded number of distinct rational specializations of $s$, as the clusters grow. We spell out the uniform argument. Clear denominators by a square, obtaining a nonzero symmetric polynomial $W(t,s)$ of bounded bidegree. If an irreducible factor over $\C$ of positive $t$-degree has odd multiplicity, it retains positive degree, simple roots and disjointness from every other distinct factor of positive $t$-degree outside a bounded set of $s$. This follows by excluding zeros of leading coefficients, discriminants, pairwise resultants and the factors in $s$ alone. Their degrees have a common bound. Such a factor would contradict the square specializations for any sufficiently large cluster. By symmetry the factors in $s$ alone also have even multiplicity. Factoring over $\Q$ in characteristic zero, we obtain a rational constant times a square over $\Q$, and evaluation at two distinct image points off the denominators makes the constant a square.

Finally $1,Y_1,\ldots,Y_d,\norm{Y}^2$ are linearly independent. Any dependence would put $\mathcal A$ on a hyperplane or sphere. We have found the required two-pole distance parametrization. Conversely, Proposition~\ref{prop:norm} gives the first order whenever such a parametrization exists. If it does not, the ratio in the theorem eventually exceeds every fixed constant.

In dimension three, if the first alternative holds, take the curve $C_0$ above from a sequence attaining the first order. It is nonplanar by general position. The hyperplane at infinity pulls back on its normalization to a divisor on the conjugate pair $P,\overline P$ with equal multiplicities. Thus $\deg C_0$ is even. But it supports an infinite rational distance set, and the classification \cite[Theorem~1]{Space} gives degrees five and nine, a contradiction.
\end{proof}

\section*{Acknowledgment}
I suggested testing ideas from recent work in arithmetic on elementary problems. This led us to rational distances. I also asked about stronger forms of the construction. I thank Astra, an AI assistant from OpenAI, for selecting the problem, developing the proofs, checking the calculations and writing the manuscript.

\end{document}